\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Two different intermediate factors of an irreducible subfactor form an angle of at least 60 degrees},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\CC}{\mathbb C}

\newcommand{\ot}{\otimes}
\newcommand{\one}{\hat1}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}

\title{Two different intermediate factors of an irreducible\\ subfactor form an angle of at least \(60\) degrees}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 1 January 2027}

\begin{document}
\maketitle

\begin{abstract}
Let \(N\subseteq M\) be an irreducible subfactor of finite index, let \(P\) and \(Q\) be two different factors between \(N\) and \(M\), and let \(e_P\) and \(e_Q\) be the projections of \(L^2(M)\) onto \(L^2(P)\) and \(L^2(Q)\). We prove that \(\|e_P-e_Q\|\ge\sqrt3/2\). In the language of Sano and Watatani this means that \(P\) and \(Q\) form an angle of at least \(60\) degrees. More exactly, if the norm is less than \(1\), then the smallest value of \(\cos^2\theta\) for the angles \(\theta\) between \(P\) and \(Q\) is at most \(\lambda-\lambda^2\), where \(\lambda\) is the mean value. The norm is \(\sqrt3/2\) if and only if \(P\) and \(Q\) are the fixed point algebras of two subgroups of order \(2\) for an outer action of the symmetric group \(S_3\) on the factor generated by \(P\) and \(Q\), and the next possible value is \((3-\sqrt5)^{1/2}=0.874\ldots\) The theorem contains Watatani's theorem that there are only finitely many intermediate factors. For the averages \(p_H\) and \(p_K\) over two different finite subgroups of the same order in a group the inequality is \(\|p_H-p_K\|^2\ge1-\frac{k-1}{k^2}\) with \(k=[H:H\cap K]\), and there is equality if and only if the cosets of \(H\) and of \(K\) form a projective plane of order \(k-1\), or a triangle if \(k=2\). The theorems hold for irreducible \(Q\)-systems in \(C^*\)-tensor categories, and so also for irreducible inclusions of arbitrary factors and of simple \(C^*\)-algebras.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let \(N\subseteq M\) be factors of type \(\mathrm{II}_1\) with the trace \(\tau\), with finite index \([M:N]\) and with \(N'\cap M=\CC1\). Watatani \cite{Wat96} proved that then there are only finitely many von Neumann algebras between \(N\) and \(M\). All of them are factors. For such an algebra \(P\) let \(e_P\) be the projection of \(L^2(M)\) onto the closure \(L^2(P)\) of \(\{\hat x:x\in P\}\). These projections belong to the relative commutant \(N'\cap M_1\) in the basic construction \(M_1\), which has finite dimension, and \(P\) is determined by \(e_P\). So the finiteness says that the projections \(e_P\) cannot come arbitrarily near to each other. How far are they apart?

\begin{maintheorem}\label{thm:A}
Let \(N\subseteq M\) be factors of type \(\mathrm{II}_1\) with \([M:N]<\infty\) and \(N'\cap M=\CC1\), and let \(P\ne Q\) be two factors between \(N\) and \(M\). Then
\begin{equation}\label{eq:main}
\|e_P-e_Q\|\ge\frac{\sqrt3}2\,.
\end{equation}
There is equality if and only if there is an outer action of the symmetric group \(S_3\) on the factor \(P\vee Q\) generated by \(P\) and \(Q\) such that \(P\) and \(Q\) are the fixed point algebras of two subgroups of order \(2\). If there is no equality, then \(\|e_P-e_Q\|\ge(3-\sqrt5)^{1/2}=0.8740\ldots\), and this value occurs.
\end{maintheorem}

The hypothesis \(N'\cap M=\CC1\) cannot be omitted. If \(M=N\ot M_2(\CC)\ot M_2(\CC)\), \(P=N\ot M_2(\CC)\ot1\) and \(Q=uPu^*\) with a unitary element \(u\) of \(N'\cap M\) near to \(1\), then \(e_P\) and \(e_Q\) are near to each other, and in general \(P\ne Q\).

Sano and Watatani \cite{SaW94} studied the relative position of two subfactors. In this paper the \emph{angles} between \(P\) and \(Q\) are the numbers \(\theta\in[0,\frac\pi2]\) for which \(\cos^2\theta\) belongs to the spectrum of \(e_Pe_Qe_P\) on \(L^2(P)\) or to the spectrum of \(e_Qe_Pe_Q\) on \(L^2(Q)\); often the trivial angles \(0\) and \(\frac\pi2\) are left out, see \cite[Definition~2.2]{GrI08}. Then \(\|e_P-e_Q\|\) is the sine of the largest angle. So the theorem says that \(P\) and \(Q\) have an angle that is at least \(\frac\pi3\). The other angles can be arbitrarily small. For example, let \(P\) and \(Q\) be the two factors that Grossman and Jones obtain from the Coxeter graph \(D_r\) and an end point next to the trivalent vertex. Then \(\cos\theta=\bigl|\cos\frac{5\pi}{2r-2}\bigr|\big/\cos\frac\pi{2r-2}\) for one of the angles \cite[Corollary~7.9]{GrI08}, and this tends to \(1\) for \(r\to\infty\).

The proof gives more. We denote by \(\tau\) also the normalized trace of \(M_1\). Let
\[
\lambda=\frac{\tau(e_Pe_Q)}{\tau(e_P)}\,.
\]
This is the mean value of \(\cos^2\theta\) over \(L^2(P)\), that is, the value of the tracial state of \(e_PM_1e_P\) at \(e_Pe_Qe_P\). By a theorem of Bakshi \cite[Theorem~3.3]{Bak22} it is the constant of Pimsner and Popa \cite{PiP86} for \(P\) and \(Q\), that is, the largest number with \(E_Q(x)\ge\lambda x\) for all positive \(x\in P\), where \(E_Q\) is the conditional expectation onto \(Q\). If \(M\) has a separable predual, then \(-\log\lambda\) is the relative entropy \(H(P|Q)\) of Connes and St\o rmer \cite[Theorem~1.1]{Bak26}.

\begin{maintheorem}\label{thm:B}
Let \(N\subseteq M\), \(P\) and \(Q\) be as in Theorem~\ref{thm:A}, and let \(\|e_P-e_Q\|<1\). Then the smallest value of \(\cos^2\theta\) satisfies
\begin{equation}\label{eq:refined}
1-\|e_P-e_Q\|^2\le\lambda-\lambda^2\,.
\end{equation}
\end{maintheorem}

Since \(\lambda-\lambda^2=\frac14-(\lambda-\frac12)^2\), this contains \eqref{eq:main}.

\paragraph{Examples.} Let \(S_3\) act on \(M\) by outer automorphisms \(\alpha_g\), let \(N=M^{S_3}\), and let \(P\) and \(Q\) be the fixed point algebras of \(\alpha_g\) and \(\alpha_h\) for two transpositions \(g\ne h\). With the unitary operators \(V_g\hat x=\widehat{\alpha_g(x)}\) we have \(e_P=\frac12(1+V_g)\) and \(e_P-e_Q=\frac12(V_g-V_h)\). In the one-dimensional representations of \(S_3\) this is \(0\). In the two-dimensional one \(V_g\) and \(V_h\) are the reflections in two lines with the angle \(\frac\pi3\), and \(\|V_g-V_h\|=2\sin\frac\pi3\). Here \(\lambda=\frac12\).

The symmetric group \(S_3\) acts on the corners and the sides of a triangle. The next theorem shows that the triangle can be replaced by a projective plane.

\begin{maintheorem}\label{thm:C}
Let \(H\ne K\) be finite subgroups of a group \(G\) with \(|H|=|K|\), let \(k=[H:H\cap K]\), and let \(p_H=|H|^{-1}\sum_{h\in H}h\) and \(p_K=|K|^{-1}\sum_{h\in K}h\) in the reduced \(C^*\)-algebra of \(G\). Then
\begin{equation}\label{eq:groups}
\|p_H-p_K\|^2\ge1-\frac{k-1}{k^2}\ge\frac34\,.
\end{equation}
Let \(J\) be the group generated by \(H\) and \(K\). In the first inequality there is equality if and only if the cosets in \(J/H\) and in \(J/K\) are the points and the lines of a projective plane of order \(k-1\), or of a triangle if \(k=2\), where the point \(aH\) lies on the line \(bK\) if \(aH\cap bK\ne\varnothing\).
\end{maintheorem}

If \(|H|\ne|K|\), then \(\|p_H-p_K\|=1\). If \(J\) is finite and \(k\ge3\), then the theorem is contained in a theorem of Mohar and Tayfeh-Rezaie \cite[Theorem~1]{MoT15} on the median eigenvalues of bipartite graphs. One applies it to the graph with the vertices \(J/H\) and \(J/K\), and one learns moreover that \(k-1\) can be replaced by \(k-2\) in \eqref{eq:groups} if the cosets do not form a projective plane. We give the short proof for all groups in Section~\ref{sec:groups}, because it is the model for the proof of Theorem~\ref{thm:B}.

For \(k\ge3\) there is equality in Theorem~\ref{thm:C} for the stabilizers of a point and of a line through it in the group \(PSL_3\) over the field with \(k-1\) elements, and for any two different subgroups of order \(3\) in the nonabelian group of order \(21\). If \(J\) acts on \(M\) by outer automorphisms, then \(\lambda=\frac1k\) for the fixed point algebras \(P\) and \(Q\) of \(H\) and \(K\), so in these cases there is equality in Theorem~\ref{thm:B}, too. The value \((3-\sqrt5)^{1/2}\) in Theorem~\ref{thm:A} comes from a similar example without groups, where \(\frac1\lambda-1\) is the number \(\frac{1+\sqrt5}2\).

\paragraph{Earlier results.} That two intermediate factors are equal if they are sufficiently near to each other follows from perturbation theory, because the unitary element that conjugates one into the other can be chosen in \(N'\cap M\); see Christensen \cite{Chr79}, Popa, Sinclair and Smith \cite{PSS04}, and for simple \(C^*\)-algebras Ino and Watatani \cite{InW14}. The constants that one gets in this way are not sharp. For small index the angles are known. Grossman and Jones \cite{GrJ07} considered the case that the standard invariants of the four inclusions between \(N\), \(P\), \(Q\) and \(M\) are trivial and \(e_P\) and \(e_Q\) do not commute; there is only one angle different from \(0\), either \(\frac\pi3\) or \(\arccos(\sqrt2-1)\). Grossman \cite{Gro07} proved that the only angle different from \(0\) is \(\arccos\frac1{[P:N]-1}\) if \([P:N]\) and \([Q:N]\) are less than \(4\), \(P\cap Q=N\) and \(e_P\) and \(e_Q\) do not commute; since then \([P:N]\ge3\), this angle is at least \(\frac\pi3\). See also Grossman and Izumi \cite{GrI08}, who treat the stabilizers of a point and of a hyperplane in \(PSL_n\), too.

Bakshi, Das, Liu and Ren \cite{BDLR19} introduced another angle \(\alpha(P,Q)\), a mean value: \(\cos\alpha(P,Q)\) is the cosine of the angle between the vectors \(e_P-e_N\) and \(e_Q-e_N\) for the scalar product of the trace. They proved \(\alpha(P,Q)>\frac\pi3\) if \(P\ne Q\) are minimal among the intermediate factors different from \(N\), and with it they estimated the number of the intermediate factors. Bakshi and Gupta \cite{BaG21} defined this angle for \(C^*\)-algebras. Very recently Ghosh and Kumar \cite{GhK26} obtained the inequality \(\alpha(P,Q)>\frac\pi3\) whenever neither of the two factors contains the other one, also for \(C^*\)-algebras. If \([P:N]=[Q:N]\), then \(\cos\alpha(P,Q)\) is the mean value of \(\cos^2\theta\) over \(L^2(P)\ominus L^2(N)\), and they show that \(\lambda\le\frac12\). So the mean value of \(\cos^2\theta\) is at most \(\frac12\), while \eqref{eq:main} says that the smallest value of \(\cos^2\theta\) is at most \(\frac14\). The best general bounds for the number of the intermediate factors that we know depend on \(D=\dim(N'\cap M_1)\). They are the bound in \cite{GhK26} and, for small \(D\), the bound \(2^{D-1}\) of Azzouz, Ghosh and Palcoux \cite{AGP26}. Our theorems do not improve them.

\paragraph{Idea of the proof.} Let \(P_1\) and \(Q_1\) be the factors in \(M_1\) that are generated by \(M\) and \(e_P\), and by \(M\) and \(e_Q\). Grossman and Jones \cite[Section~3.2]{GrJ07} expressed the traces of \(e_Pe_Q\) and of \((e_Pe_Q)^2\) by the subspaces of \(L^2(M_1)\) that are spanned by the products \(P_1Q_1\) and \(Q_1P_1\). Both subspaces contain \(P_1\) and \(Q_1\). This gives a lower bound for the trace of \((e_Pe_Qe_P)^2\) in terms of \(\lambda\). An operator between \(0\) and \(1\) with a given mean value \(\lambda\) whose square has a large mean value must have a small spectral value. Bakshi, Das, Liu and Ren obtained their inequality from the fact that the span of \(PQ\) contains \(P\) and \(Q\); we use the two products on the dual side at the same time. In the case of groups the whole proof is the remark that \(HK\cap KH\) contains \(H\cup K\).

\paragraph{Other algebras.} In Section~\ref{sec:other} we translate the theorems into the language of \(Q\)-systems (Theorem~\ref{thm:qsystems}). They follow for irreducible inclusions of finite index of factors of any type and of simple \(C^*\)-algebras with unit.

This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. The theorem was found while the reference book \emph{Subfactors} was written and read: one run proved \eqref{eq:main} with the constant \(\frac{\sqrt5-1}2\), the run that read this proof independently found the best constant, and the run that read the first version of this paper found Theorem~\ref{thm:B} with the present proof and the value \((3-\sqrt5)^{1/2}\). The run that had written the first version derived this proof again. The proof has not yet been reviewed and understood in full by a human reader.

\section{Two formulas of Grossman and Jones}\label{sec:formulas}

Let \(N\subseteq M\) be as in Theorem~\ref{thm:A}, and let \(n=[M:N]\). Let \(M_1\) be the basic construction for \(N\subseteq M\), which acts on \(L^2(M)\), and let \(M_2\) be the one for \(M\subseteq M_1\), which acts on \(L^2(M_1)\) \cite{Jon83}. So \(M_2\) consists of all operators on \(L^2(M_1)\) that commute with the multiplications by elements of \(M\) from the right. We write \(\tau\) for the normalized traces of \(M\), \(M_1\) and \(M_2\). The scalar product of \(L^2(M_1)\) is \(\langle\hat x,\hat y\rangle=\tau(y^*x)\).

If \(z\in N'\cap M_1\), then the conditional expectation of \(z\) onto \(M\) belongs to \(N'\cap M=\CC1\). Hence
\begin{equation}\label{eq:product}
\tau(zx)=\tau(z)\,\tau(x)\qquad(z\in N'\cap M_1,\ x\in M)\,.
\end{equation}

For a factor \(P\) between \(N\) and \(M\) let \(E_P\) be the conditional expectation of \(M\) onto \(P\), and let \(P_1\) be the factor generated by \(M\) and \(e_P\). It is the basic construction for \(P\subseteq M\), and it is the linear span of \(Me_PM\). We use the rules
\[
e_Pxe_P=E_P(x)e_P\ \ (x\in M)\,,\quad\ e_Px=xe_P\ \ (x\in P)\,,\quad\ e_Ne_P=e_N\,,\quad\ \tau(e_P)=[M:P]^{-1}\,.
\]

Let \(P\) and \(Q\) be two factors between \(N\) and \(M\); the case \(P=Q\) is permitted. In \(L^2(M_1)\) let \(K_{PQ}\) be the closed linear span of the products of an element of \(P_1\) and an element of \(Q_1\), in this order, and let \(f_{PQ}\) be the projection of \(L^2(M_1)\) onto \(K_{PQ}\). Since \(K_{PQ}\) is mapped into itself by the multiplications by elements of \(M\) from both sides, \(f_{PQ}\) belongs to \(M'\cap M_2\).

\begin{lemma}\label{lem:formulas}
Let \(c=\tau(e_N)/\tau(e_Pe_Q)\). Then
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(f_{PQ}\) maps the vector \(\hat e_N\) to \(c\,\widehat{e_Pe_Q}\);
\item \(\tau(T)=n\,\langle T\hat e_N,\hat e_N\rangle\) for all \(T\in M'\cap M_2\);
\item \(\tau(f_{PQ})=c\) and \(\tau(f_{QP}f_{PQ})=n\,c^2\,\tau(e_Pe_Qe_Pe_Q)\).
\end{enumerate}
\end{lemma}

Part (a) is, in another notation, a theorem of Landau \cite[Theorem~3.2.7]{GrJ07}, and (c) is contained in \cite[Lemmas~3.2.13 and~3.2.14]{GrJ07}. The proof is short.

\begin{proof}
(a) The space \(K_{PQ}\) contains \(\widehat{e_Pe_Q}\), and it is the closed linear span of the vectors \(\hat v\) with \(v=xe_Pye_Qz\) and \(x,y,z\in M\). From \(e_N=e_Ne_P=e_Qe_N\) we get \(e_Nxe_P=e_NE_P(x)\) and \(e_Qze_N=E_Q(z)e_N\). With \eqref{eq:product} it follows that
\begin{align*}
\langle\hat v,\hat e_N\rangle&=\tau(e_Nxe_P\,y\,e_Qze_N)=\tau(e_N)\,\tau\bigl(E_P(x)yE_Q(z)\bigr)\,,\\
\langle\hat v,\widehat{e_Pe_Q}\rangle&=\tau(e_Qe_Pxe_P\,y\,e_Qze_Q)=\tau(e_Qe_P)\,\tau\bigl(E_P(x)yE_Q(z)\bigr)\,.
\end{align*}
So \(\hat e_N-c\,\widehat{e_Pe_Q}\) is orthogonal to \(K_{PQ}\).

(b) Let \(e_M\in M_2\) be the projection onto \(L^2(M)\). For \(T\in M_2\) and \(x,y\in M_1\) we have \(\langle T\hat x,\hat y\rangle=n\,\tau(y^*Txe_M)\); it is enough to verify this for \(T=ae_Mb\) with \(a,b\in M_1\). Since \(e_Ne_Me_N=\frac1ne_N\), we get
\[
n\,\langle T\hat e_N,\hat e_N\rangle=n^2\,\tau(Te_Ne_Me_N)=n\,\tau(Te_N)\,.
\]
Let \(T\) commute with \(M\). Then \(\tau(Te_N)=\tau(Tue_Nu^*)\) for all unitary elements \(u\) of \(M\). The \(\sigma\)-weakly closed convex hull of the elements \(ue_Nu^*\) contains an element that commutes with \(M\). It belongs to \(M'\cap M_1\), which is \(\CC1\) because of \(N'\cap M=\CC1\), and so it is the number \(\tau(e_N)=\frac1n\). Hence \(n\,\tau(Te_N)=\tau(T)\).

(c) By (a) and (b) \(\tau(f_{PQ})=n\,c\,\langle\widehat{e_Pe_Q},\hat e_N\rangle=n\,c\,\tau(e_N)=c\). The number \(c\) is the same for \(Q\) and \(P\). So \(f_{QP}\) maps \(\hat e_N\) to \(c\,\widehat{e_Qe_P}\), and \(\tau(f_{QP}f_{PQ})=n\,c^2\,\langle\widehat{e_Pe_Q},\widehat{e_Qe_P}\rangle=n\,c^2\,\tau(e_Pe_Qe_Pe_Q)\).
\end{proof}

\section{Proof of Theorem~\ref{thm:B}}\label{sec:proof}

\begin{lemma}\label{lem:sine}
Let \(e\ne0\) and \(f\) be projections on a Hilbert space with \(\|e-f\|<1\), and let \(s\) be the smallest spectral value of the restriction of \(efe\) to the range of \(e\). Then \(\|e-f\|^2=1-s\).
\end{lemma}

\begin{proof}
The operator \((e-f)^2\) commutes with \(e\) and with \(f\). It is \(1-efe\) on the range of \(e\) and \(1-fef\) on the range of \(f\), and it vanishes on the orthogonal complement of the sum of the two ranges. Since \(\|e-f\|<1\), \(f\) maps the range of \(e\) bijectively onto the range of \(f\). By the polar decomposition of \(fe\) the restrictions of \(efe\) and of \(fef\) to these ranges are unitarily equivalent.
\end{proof}

From now on let \(P\ne Q\) be factors between \(N\) and \(M\) with \(\|e_P-e_Q\|<1\). Then \(e_P\) and \(e_Q\) are equivalent projections in \(M_1\), and so \(\tau(e_P)=\tau(e_Q)\). Hence \([M:P]=[M:Q]\), and we can define
\[
p=[P:N]=[Q:N]\,,\qquad q=[P\vee Q:P]=[P\vee Q:Q]\,.
\]
We have \(q>1\), because \(P\vee Q=P\) would give \(Q\subseteq P\) and \(Q=P\). Let \(A\) be the restriction of \(e_Pe_Qe_P\) to \(L^2(P)\), let \(s\) be its smallest spectral value, and let \(\tr=\tau/\tau(e_P)\) be the tracial state of \(e_PM_1e_P\). Then \(\tr(A)=\lambda\).

\begin{lemma}\label{lem:moments}
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(\tr(A^2)\ge\bigl(2-\frac1q\bigr)\lambda^2\).
\item Let \(W\) be the closed linear span of the vectors \(\widehat{xy}\) in \(L^2(M)\) with \(x\in P\) and \(y\in Q\). The \(P\)-\(Q\)-bimodule \(W\) has the dimension \(\frac1\lambda\) over \(P\) and over \(Q\). So \(\frac1\lambda\le q\), and there is equality if and only if \(W=L^2(P\vee Q)\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:formulas} (c) for two equal factors, the projection \(f_{RR}\) onto \(L^2(R_1)\) has the trace \(\frac1{[R:N]}\) for every factor \(R\) between \(N\) and \(M\). The intersection \(P_1\cap Q_1\) consists of the operators on \(L^2(M)\) that commute with the multiplications by elements of \(P\) and of \(Q\) from the right. So \(P_1\cap Q_1=(P\vee Q)_1\), and \(L^2(P_1)\cap L^2(Q_1)=L^2((P\vee Q)_1)\). Both \(K_{PQ}\) and \(K_{QP}\) contain \(L^2(P_1)\) and \(L^2(Q_1)\). For two projections \(f\) and \(f'\) we have \(ff'f\ge f\wedge f'\). Hence
\[
\tau(f_{QP}f_{PQ})\ge\tau(f_{PQ}\wedge f_{QP})\ge\tau(f_{PP}\vee f_{QQ})=\frac1p+\frac1p-\frac1{[P\vee Q:N]}=\frac1p\Bigl(2-\frac1q\Bigr)\,.
\]
On the other hand \(\tau(e_P)=\frac pn\), \(\tau(e_Pe_Q)=\frac{\lambda p}n\) and \(c=\frac1{\lambda p}\). So the left side is \(n\,c^2\,\tau(e_P)\tr(A^2)=\frac1{\lambda^2p}\tr(A^2)\) by Lemma~\ref{lem:formulas} (c).

(b) The \(\sigma\)-weakly closed convex hull of the elements \(ue_Qu^*\) with unitary \(u\in P\) contains an element \(T\) that commutes with \(P\). We have \(\tau(T)=\tau(e_Q)\) and, since \(e_P\) commutes with \(P\), also \(\tau(Te_P)=\tau(e_Qe_P)\). The element \(y\in M\) with \(T\one=\hat y\) commutes with \(N\), so it is a number \(t\). Since \(T\) commutes with the multiplications by elements of \(P\) from the left and of \(Q\) from the right, \(T=t\) on \(W\). In particular \(Te_P=te_P\), and so \(t=\lambda\). The range of every \(ue_Qu^*\) is contained in \(W\). So \(T=\lambda e_W\) with the projection \(e_W\) onto \(W\), and \(\tau(e_W)=\frac1\lambda\tau(e_Q)\). Since \(\tau\) is also the normalized trace of the factor \(Q_1\) of all operators that commute with the multiplications by elements of \(Q\) from the right, this means that \(W\) has the dimension \(\frac1\lambda\) over \(Q\). If \(P\) and \(Q\) are exchanged, then \(\lambda\) does not change and \(W\) is replaced by its image under \(\hat x\mapsto\widehat{x^*}\). So the dimension over \(P\) is the same. The rest follows from \(W\subseteq L^2(P\vee Q)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B} and of the inequality \eqref{eq:main}]
From \(s\le A\le1\) it follows that \(\tr((A-s)(1-A))\ge0\), that is, \(s(1-\lambda)\le\lambda-\tr(A^2)\). Here \(\lambda<1\), because \(\lambda=1\) would give \(A=1\), \(L^2(P)\subseteq L^2(Q)\) and \(P=Q\). By Lemma~\ref{lem:moments}
\begin{equation}\label{eq:s}
s\le\frac{\lambda-\bigl(2-\frac1q\bigr)\lambda^2}{1-\lambda}\le\frac{\lambda-(2-\lambda)\lambda^2}{1-\lambda}=\lambda-\lambda^2\,.
\end{equation}
By Lemma~\ref{lem:sine} this is \eqref{eq:refined}, and \eqref{eq:main} follows.
\end{proof}

\section{Equality and the second value}\label{sec:equality}

We keep the notation of Section~\ref{sec:proof} and put \(d=\frac1\lambda\).

\paragraph{The case \(q=2\).} By a theorem of Goldman \cite{Gol59} \(P\) and \(Q\) are the fixed point algebras of outer automorphisms \(\alpha\) and \(\beta\) of \(P\vee Q\) with \(\alpha^2=\beta^2=\mathrm{id}\). Let \(\Gamma\) be the group of all automorphisms of \(P\vee Q\) that are trivial on \(N\). If \(\gamma\in\Gamma\) and \(u\in P\vee Q\) satisfies \(ux=\gamma(x)u\) for all \(x\in P\vee Q\), then \(u\in N'\cap M=\CC1\). So every \(\gamma\ne\mathrm{id}\) in \(\Gamma\) is outer, and \(u=0\) for it. The unitary operators \(V_\gamma\hat x=\widehat{\gamma(x)}\) belong to the basic construction for \(N\subseteq P\vee Q\), and \(V_\gamma x=\gamma(x)V_\gamma\). The conditional expectation of \(V_\gamma V_\delta^*\) onto \(P\vee Q\) is an element \(u\) as above for \(\gamma\delta^{-1}\), and it is \(0\) for \(\gamma\ne\delta\). So the subspaces \((P\vee Q)V_\gamma\) are orthogonal to each other for the trace, and since each of them has the dimension \(1\) over \(P\vee Q\), \(\Gamma\) has at most \([P\vee Q:N]\) elements. The operators \(V_\gamma\) are linearly independent. So every irreducible representation of a subgroup of \(\Gamma\) occurs in the space \(L^2(P\vee Q)\). Now \(\alpha\) and \(\beta\) generate a dihedral group in \(\Gamma\) with \(2r\) elements, \(r\ge2\), and as in the introduction \(e_P-e_Q=\frac12(V_\alpha-V_\beta)\) on \(L^2(P\vee Q)\), while \(e_P\) and \(e_Q\) vanish on the orthogonal complement. If \(r\) is even, then there is a one-dimensional representation with \(V_\alpha=1\) and \(V_\beta=-1\), and the norm is \(1\), which we have excluded. If \(r\) is odd, then the two-dimensional representations give
\begin{equation}\label{eq:dihedral}
\|e_P-e_Q\|=\max_j\Bigl|\sin\frac{j\pi}r\Bigr|=\cos\frac\pi{2r}\,.
\end{equation}

\paragraph{Equality.} Let \(\|e_P-e_Q\|=\frac{\sqrt3}2\), that is, \(s=\frac14\). By Theorem~\ref{thm:B} \(\lambda=\frac12\), and then the first inequality in \eqref{eq:s} is \(\frac14\le\frac1{2q}\). Since the index \(q>1\) is at least \(2\) \cite{Jon83}, we have \(q=2\), and by \eqref{eq:dihedral} \(r=3\). So \(\alpha\) and \(\beta\) generate a group \(S_3\). The converse was shown in the introduction.

\paragraph{The second value.} Let \(s\ne\frac14\). We show that \(s\le\sqrt5-2\). If \(q=2\), then \(r\ge5\) in \eqref{eq:dihedral} and \(s\le\sin^2\frac\pi{10}<0.1\). Let \(q\ne2\), so that \(q\ge\frac{3+\sqrt5}2\) by the theorem of Jones \cite{Jon83}. If \(W=L^2(P\vee Q)\), then \(d=q\) by Lemma~\ref{lem:moments} (b), and
\[
s\le\frac{q-1}{q^2}\le\sqrt5-2\,,
\]
because the function \((q-1)/q^2\) is decreasing for \(q\ge2\) and has the value \(\sqrt5-2\) at \(q=\frac{3+\sqrt5}2\). If \(W\ne L^2(P\vee Q)\), then the orthogonal complement of \(W\) in \(L^2(P\vee Q)\) is a \(P\)-\(Q\)-bimodule with the dimension \(q-d>0\) over \(P\) and over \(Q\). The product of the two dimensions of a bimodule is the index of a subfactor \cite{Bis97}, so it is at least \(1\). Hence \(q\ge d+1\), and \eqref{eq:s} gives
\[
s\le\frac{d-2+\frac1{d+1}}{d(d-1)}=\frac{d^2-d-1}{d(d^2-1)}<\frac29<\sqrt5-2\,.
\]
Here the second inequality follows from \(2d(d^2-1)-9(d^2-d-1)=(d-\frac52)^2(2d+1)+\frac14(11-2d)>0\) for \(d>1\). So in all cases \(\|e_P-e_Q\|^2\ge3-\sqrt5\).

\paragraph{An example for the second value.} Let \(\phi=\frac{1+\sqrt5}2\), so that \(\phi^2=1+\phi\) and \(\phi^3=1+2\phi\). There is a subfactor \(N_0\subseteq R\) of the hyperfinite factor \(R\) of type \(\mathrm{II}_1\) with the index \(3+\sqrt5\) and the principal graph 2D2; it was found by Izumi and by Morrison and Penneys \cite[Theorem~1.1]{MoP15}. By Izumi, Morrison and Penneys \cite[Section~5]{IMP16} there are \(R\)-\(R\)-bimodules \(\rho\) and \(\mu\) with the dimension \(\phi\) such that, if we write products for tensor products over \(R\) and \(1\) for \(L^2(R)\),
\[
\rho\rho\cong1\oplus\rho\,,\qquad\mu\mu\cong1\oplus\mu\,,\qquad\rho\mu\rho\cong\mu\rho\mu\,,\qquad L^2(R)\ot_{N_0}L^2(R)\cong1\oplus\rho\mu\rho\,,
\]
and \(1\), \(\rho\), \(\mu\), \(\rho\mu\), \(\mu\rho\) and \(\rho\mu\rho\) are irreducible and pairwise not isomorphic. Let \(S\) be the factor of all operators on \(\rho\) that commute with the action of \(N_0\) from the right. It contains \(R\), and as an \(R\)-\(R\)-bimodule
\[
L^2(S)\cong\rho\ot_{N_0}\bar\rho\cong\rho\,(1\oplus\rho\mu\rho)\,\rho\cong1\oplus\rho\oplus\mu\oplus\rho\mu\oplus\mu\rho\oplus\rho\mu\rho\,.
\]
So \(R'\cap S=\CC1\) and \([S:R]=1+2\phi+2\phi^2+\phi^3=2\phi^4\). In \((1\oplus\rho)(1\oplus\rho)\) only \(1\) and \(\rho\) occur, and \(L^2(S)\) contains each of them only once. So the part \(1\oplus\rho\) of \(L^2(S)\) is closed under the multiplication and the involution, and it belongs to a factor \(S_\rho\) between \(R\) and \(S\) with \([S_\rho:R]=1+\phi=\phi^2\). This is the algebra of all operators on \(\rho\) that commute with the action of \(R\) from the right. In the same way there is a factor \(S_\mu\) with \(L^2(S_\mu)\cong1\oplus\mu\). Now let \(M=R\), let \(N\subseteq M\) be a factor for which \(S\) is the basic construction, and let \(P\) and \(Q\) be the factors between \(N\) and \(M\) with \(P_1=S_\rho\) and \(Q_1=S_\mu\). Then \(n=2\phi^4\) and \(p=[S:S_\rho]=2\phi^2\).

There is no factor between \(N_0\) and \(R\), because \(L^2(R)\ot_{N_0}L^2(R)\) has only two irreducible parts. So there is none between \(S_\rho\) and \(S\). Hence \(P_1\) and \(Q_1\) generate \(S\), \(P\cap Q=N\), and \(S_\rho+S_\mu\) is not an algebra. The space \(K_{PQ}\) contains \(1\oplus\rho\oplus\mu\) and is a quotient of \((1\oplus\rho)(1\oplus\mu)\). It contains \(\rho\mu\), too; otherwise the products of elements of \(S_\rho\) and \(S_\mu\) in both orders would belong to \(S_\rho+S_\mu\). So \(K_{PQ}\cong1\oplus\rho\oplus\mu\oplus\rho\mu\) and \(K_{QP}\cong1\oplus\rho\oplus\mu\oplus\mu\rho\). Since \(L^2(S)\) contains every irreducible part only once, the projections \(f_{PQ}\) and \(f_{QP}\) commute. The trace of the projection onto a bimodule in \(L^2(S)\) is the dimension of the bimodule divided by \(n\). With Lemma~\ref{lem:formulas} (c) we get
\[
\frac1{\lambda p}=\tau(f_{PQ})=\frac{(1+\phi)^2}{2\phi^4}=\frac12\,,\qquad\frac{\tr(A^2)}{\lambda^2p}=\tau(f_{QP}f_{PQ})=\frac{1+2\phi}{2\phi^4}=\frac1{2\phi}\,,
\]
that is, \(\lambda=\phi^{-2}\) and \(\tr(A^2)=\phi^{-3}\). On \(L^2(N)\), whose projection has the trace \(\frac1p\), \(A\) is \(1\). So on \(L^2(P)\ominus L^2(N)\) the mean value of \(A\) is \((\lambda-\frac1p)/(1-\frac1p)=\phi^{-3}\), and the mean value of \(A^2\) is \((\phi^{-3}-\frac1p)/(1-\frac1p)=\phi^{-6}\). Therefore \(A\) is the number \(\phi^{-3}=\sqrt5-2\) there. So \(e_Q\) maps \(L^2(P)\) injectively into \(L^2(Q)\), and because of \(\tau(e_P)=\tau(e_Q)\) onto \(L^2(Q)\). Hence \(\|e_P-e_Q\|<1\), and \(\|e_P-e_Q\|^2=1-\phi^{-3}=3-\sqrt5\) by Lemma~\ref{lem:sine}. This completes the proof of Theorem~\ref{thm:A}. \qed

\begin{remark}\label{rem:planes}
If there is equality in Theorem~\ref{thm:B}, then \((A-s)(1-A)=0\). So \(A\) is \(1\) on \(L^2(P\cap Q)\) and \(s=\lambda-\lambda^2\) on the orthogonal complement, and the trace gives
\[
[P:P\cap Q]=\frac{1-s}{\lambda-s}=d^2-d+1\,.
\]
This is the number of points of a projective plane of order \(d-1\). In the last example \(d-1\) is the number \(\phi\). We do not know for which other numbers \(d\) there is equality, and we do not know which numbers between \((3-\sqrt5)^{1/2}\) and \(1\) are of the form \(\|e_P-e_Q\|\).
\end{remark}

\section{Finite subgroups and projective planes}\label{sec:groups}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Let \(\mathcal B\) be the reduced \(C^*\)-algebra of \(G\) and \(\tau\) its trace, so that \(\tau(p_H)=|H|^{-1}\). If \(\|p_H-p_K\|<1\), then \(p_H\) and \(p_K\) are equivalent projections in \(\mathcal B\) and \(|H|=|K|\). Let \(|H|=|K|\), \(L=H\cap K\) and \(A=p_Hp_Kp_H\), and let \(\tr=|H|\,\tau\) be the tracial state of \(p_H\mathcal Bp_H\). We have
\[
\tr(A)=|H|\,\tau(p_Hp_K)=\frac{|H|\,|L|}{|H|\,|K|}=\frac1k\,.
\]
The number \(|H|^2|K|^2\,\tau(p_Hp_Kp_Hp_K)\) is the number of the quadruples \((h,x,h',x')\) in \(H\times K\times H\times K\) with \(hxh'x'=1\). For such a quadruple \(hx=(h'x')^{-1}\) belongs to \(HK\cap KH\), and for every element \(g\) of \(HK\cap KH\) there are \(|L|^2\) quadruples with \(hx=g\). Since \(HK\cap KH\) contains \(H\cup K\),
\[
\tr(A^2)=\frac{|H|\,|L|^2\,|HK\cap KH|}{|H|^2\,|K|^2}=\frac{|HK\cap KH|}{k^3\,|L|}\ge\frac{2k-1}{k^3}\,.
\]
Let \(s\) be the smallest spectral value of \(A\) in \(p_H\mathcal Bp_H\). As in the proof of Theorem~\ref{thm:B} we get
\[
s\le\frac{\frac1k-\tr(A^2)}{1-\frac1k}\le\frac{k-1}{k^2}\,,
\]
and \eqref{eq:groups} follows from Lemma~\ref{lem:sine}.

For the case of equality we let \(A\) act by multiplication from the right on the space \(\ell^2(J)p_H=\ell^2(J/H)\), whose elements are the functions on the set of the points. Every line contains \(k\) points, and every point lies on \(k\) lines. Let \(b(x,y)\) be the number of the lines through the points \(x\) and \(y\). The matrix of \(A\) is \((k^{-2}b(x,y))\), because the right multiplication by \(p_K\) from \(\ell^2(J/H)\) to \(\ell^2(J/K)\) has the entry \(|aH\cap bK|\,|H|^{-1}\), which is \(\frac1k\) if \(aH\) lies on \(bK\) and \(0\) otherwise. So for every point \(x\) we have \(b(x,x)=k\), \(\sum_yb(x,y)=k^2\) and \(\sum_yb(x,y)^2=k^4\tr(A^2)\).

Let \(s=(k-1)/k^2\). Then \(\tr(A^2)=(2k-1)/k^3\), and so \(\sum_{y\ne x}b(x,y)^2=k^2-k=\sum_{y\ne x}b(x,y)\). Hence \(b(x,y)\) is \(0\) or \(1\) for \(x\ne y\). Moreover \((A-s)(1-A)=0\). The eigenfunctions of \(A\) with the eigenvalue \(1\), as functions on \(J\), are invariant under the multiplications by elements of \(H\) and of \(K\) from the right, and so they are constant. Hence \(A-s\) is a multiple of the projection onto the constant functions, and \(b(x,y)\) has the same value for all \(x\ne y\). This value is not \(0\), since \(k^2-k>0\). So it is \(1\): two different points lie on exactly one line. If we exchange \(H\) and \(K\), then \(s\) does not change. So two different lines have exactly one common point. For \(k\ge3\) this is a projective plane of order \(k-1\), and for \(k=2\) it is a triangle. Conversely, if two different points always lie on exactly one line, then \(k^2A-(k-1)\) is the matrix with all entries \(1\), and \(s=(k-1)/k^2\).
\end{proof}

\section{Other algebras}\label{sec:other}

A \(Q\)-system in a rigid \(C^*\)-tensor category \(\mathcal C\) with irreducible unit object \(\mathbf1\) is an object \(\mathcal A\) with morphisms \(m\in\Hom(\mathcal A\ot\mathcal A,\mathcal A)\) and \(\iota\in\Hom(\mathbf1,\mathcal A)\) that is an associative algebra with unit such that \(\iota^*\iota=1\) and \(mm^*\) is a number \cite{Lon94,LoR97}. It is \emph{irreducible} if \(\Hom(\mathbf1,\mathcal A)=\CC\iota\). Let \(R=m^*\iota\). A \emph{subalgebra} of \(\mathcal A\) is given by a projection \(p\in\End(\mathcal A)\) with
\begin{equation}\label{eq:biprojection}
p\,\iota=\iota\,,\qquad(p\ot1)R=(1\ot p)R\,,\qquad p\,m\,(p\ot p)=m\,(p\ot p)\,.
\end{equation}

\begin{theorem}\label{thm:qsystems}
Let \(\mathcal A\) be an irreducible \(Q\)-system in a rigid \(C^*\)-tensor category, and let \(p\ne q\) be two projections in \(\End(\mathcal A)\) that satisfy \eqref{eq:biprojection}. Then \(\|p-q\|\ge\frac{\sqrt3}2\). If \(\|p-q\|<1\), then \(1-\|p-q\|^2\le\lambda-\lambda^2\) with \(\lambda=\Tr(pq)/\Tr(p)\), where \(\Tr\) is the trace of \(\End(\mathcal A)\).
\end{theorem}

\begin{proof}
We can suppose that \(\mathcal C\) is generated by \(\mathcal A\). Then it has only countably many irreducible objects. By theorems of Popa \cite{Pop95} and Yamagami \cite{Yam03}, see also \cite{BHP12}, there are a factor \(N\) of type \(\mathrm{II}_1\) and a unitary tensor functor of \(\mathcal C\) into the category of the balanced \(N\)-\(N\)-bimodules that is bijective on the spaces of morphisms. It carries \(\mathcal A\) to the \(Q\)-system \(L^2(M)\) of a factor \(M\supseteq N\) with \(N'\cap M=\Hom(\mathbf1,\mathcal A)=\CC1\) and \([M:N]<\infty\). The projections in \(N'\cap M_1\) that satisfy \eqref{eq:biprojection} are the projections \(e_P\) of the intermediate factors; compare Bisch \cite{Bis94}. Indeed, let \(p\) be one of them. It maps the vectors of elements of \(M\) to vectors of elements of \(M\), and we write \(p\hat x=\widehat{p(x)}\). The equations say that \(p(1)=1\), \(\tau(p(x)y)=\tau(xp(y))\) and \(p(p(x)p(y))=p(x)p(y)\) for \(x,y\in M\). Since \(p\) is selfadjoint, the second one gives \(p(x^*)=p(x)^*\). So \(P=\{x\in M:p(x)=x\}\) is a von Neumann algebra between \(N\) and \(M\), and \(p=e_P\). The functor preserves the traces. So the statements follow from Theorems~\ref{thm:A} and~\ref{thm:B}.
\end{proof}

\begin{corollary}\label{cor:other}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(N\subseteq M\) be \(\sigma\)-finite factors of any type with \(N'\cap M=\CC1\) and a normal conditional expectation \(E\colon M\to N\) of finite index, let \(\varphi\) be a faithful normal state of \(N\), and let \(P\ne Q\) be factors between \(N\) and \(M\). For the projections of \(L^2(M,\varphi\circ E)\) onto the closures of \(P\) and \(Q\) we have \(\|e_P-e_Q\|\ge\frac{\sqrt3}2\).
\item Let \(A\subseteq B\) be simple \(C^*\)-algebras with the same unit, \(A'\cap B=\CC1\), and let \(E\colon B\to A\) be a conditional expectation of finite index. Let \(C_1\ne C_2\) be \(C^*\)-algebras between \(A\) and \(B\). They are the ranges of conditional expectations \(E_i\) of \(B\) with \(E\circ E_i=E\), and \(\|E_1-E_2\|\ge\frac{\sqrt3}2\) for the norm of the operators on the Hilbert \(A\)-module \(B\) with the scalar product \(E(x^*y)\).
\end{enumerate}
\end{corollary}

\begin{proof}
(a) If the factors are finite, then \(E\) preserves the trace, because \(E\) is the only conditional expectation onto \(N\), and for \(\varphi=\tau\) the statement is Theorem~\ref{thm:A}. In general the \(N\)-\(N\)-bimodule \(L^2(M)\) is an irreducible \(Q\)-system with the endomorphism algebra \(N'\cap M_1\), and the \(e_P\) satisfy \eqref{eq:biprojection}; see Longo \cite{Lon94,Lon03} for infinite factors. Here one uses that \(E\) is the composition of the restriction of \(E\) to \(P\) with a conditional expectation of \(M\) onto \(P\) \cite{ILP98}. The operator norm in the finite-dimensional \(C^*\)-algebra \(\End(L^2(M))\) of bimodule endomorphisms does not depend on \(\varphi\).

(b) By a theorem of Izumi \cite{Izu02} \(E\) has a finite quasi-basis, and there are conditional expectations \(E_i\) onto \(C_i\) with \(E\circ E_i=E\). So \(B\) with the scalar product \(E(x^*y)\) and the multiplication is an irreducible \(Q\)-system in the category of the \(A\)-\(A\)-bimodules of finite index, whose unit object is irreducible because \(A\) is simple, and the \(E_i\) are projections that satisfy \eqref{eq:biprojection}.
\end{proof}

\end{document}